\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=1.12in,right=1.12in,top=1in,bottom=1.12in]{geometry}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{listings}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Om}{\Omega}
\title[A114137: the odd-gap conjecture]{A counterexample to the A114137\\odd-gap conjecture}
\author{Riley Sturgill}
\date{October 4, 2026}
\hypersetup{pdftitle={A Counterexample to the A114137 Odd-Gap Conjecture},
  pdfauthor={Riley Sturgill},
  pdfsubject={Number theory; covering congruences; a kernel-checked Lean proof}}

\begin{document}
\begin{abstract}
Let $a(n)$ be the difference between $2^n$ and the least odd semiprime
strictly greater than $2^n$, as in OEIS A114137. We give an explicit
137-digit odd integer that never occurs as $a(n)$, thereby answering
the question whether every odd positive integer occurs in this
sequence in the negative. The proof uses 44 distinct odd primes and a
double covering of the exponent classes modulo 1260. Every number
$2^n+K$ has two distinct prescribed prime divisors; a uniform size
bound forces at least three prime factors counted with multiplicity.
The same certificate excludes an entire arithmetic progression of
odd gaps. A single Lean file formalizes the counterexample.
\end{abstract}
\maketitle

\section{Introduction}

Throughout, $\N=\{0,1,2,\ldots\}$, and $\Om(m)$ denotes the number of
prime factors of a positive integer $m$, counted with multiplicity.
A semiprime is an integer $m>1$ satisfying $\Om(m)=2$; squares of primes
are included. Define
\begin{equation}\label{eq:sequence}
 a(n)=\min\{s\in\N:s>2^n,\ \Om(s)=2,\ s\text{ odd}\}-2^n.
\end{equation}
The set in \eqref{eq:sequence} is nonempty, since it contains the square
of any sufficiently large odd prime. The entry A114137, introduced by
Jonathan Vos Post in 2006, asks whether every odd number occurs in this
sequence \cite{oeis}. The corresponding question is
\texttt{OeisA114137.conjecture2} in the Formal Conjectures repository
\cite{formal}.

\begin{theorem}\label{thm:main}
Let $K$ be the following integer:
\begin{equation}
\begin{aligned}
K ={}& 553010223918920803669874020524426937957457428322\cdot 10^{89}\\
&{}+ 339115508707224316759025727961261477633614963770\cdot 10^{41}\\
&{}+ 87880005943114519080261763859041224322117
\end{aligned}
\end{equation}

Then $K$ is odd and
\begin{equation}\label{eq:omega}
 \Om(2^n+K)\geq 3\qquad(n\in\N).
\end{equation}
In particular, $a(n)\ne K$ for every $n\in\N$, and the assertion that
every odd positive integer occurs in A114137 is false.
\end{theorem}

The argument is a multiple-cover version of the classical covering
congruence method used in work on Sierpi\'nski and Riesel numbers; see,
for example, \cite{coverings}. The concrete contribution here is the
certificate in Table~\ref{tab:cover}, its application to the additive
family $2^n+K$, and the resulting excluded gap. The construction does
not depend on unproved statements about the distribution of primes.

\section{A double-cover criterion}

\begin{lemma}\label{lem:criterion}
Let $T$ and $R$ be positive integers. Suppose that a finite list of
triples $(p_i,d_i,r_i)$ satisfies the following conditions:
\begin{enumerate}
\item The $p_i$ are distinct primes with $p_i\leq R$.
\item Each $d_i$ is a positive divisor of $T$, $0\leq r_i<d_i$, and
      $2^{d_i}\equiv1\pmod{p_i}$.
\item Every residue modulo $T$ lies in at least two of the classes
      $n\equiv r_i\pmod{d_i}$.
\end{enumerate}
If $K>R^2$ and $K\equiv-2^{r_i}\pmod{p_i}$ for every $i$, then
$\Om(2^n+K)\geq3$ for all $n\in\N$.
\end{lemma}

\begin{proof}
Fix $n\in\N$. Since $d_i\mid T$, the double-cover condition supplies
distinct indices $i,j$ for which
$n\equiv r_i\pmod{d_i}$ and $n\equiv r_j\pmod{d_j}$. The period
congruence and the condition on $K$ give
\[
 2^n+K\equiv2^{r_i}+K\equiv0\pmod{p_i},
 \qquad
 2^n+K\equiv0\pmod{p_j}.
\]
The primes $p_i$ and $p_j$ are distinct, so their product divides
$2^n+K$. Write $2^n+K=p_ip_ju$ with $u\in\N$. Because
\[
 2^n+K>K>R^2\geq p_ip_j,
\]
we have $u>1$. Therefore
$\Om(2^n+K)=2+\Om(u)\geq3$.
\end{proof}

\begin{remark}
Two prime divisors alone would not exclude a semiprime: the number
could equal their product. The strict size bound eliminates exactly
this possibility. The third prime factor may equal one of the first
two; the conclusion concerns factors counted with multiplicity.
\end{remark}

\section{The explicit certificate}

We use $T=1260$ and $R=1765891$. The 44 triples are listed in
Table~\ref{tab:cover}. Each modulus $d_i$ divides $1260$, and each row
satisfies
\begin{equation}\label{eq:rows}
 2^{d_i}\equiv1\pmod{p_i},\qquad
 2^{r_i}+K\equiv0\pmod{p_i}.
\end{equation}
Only the displayed period congruence is needed; no claim that $d_i$
is the least possible period is required.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{9pt}
\begin{tabular}{rrr@{\hspace{1cm}}rrr}
\toprule
$p_i$ & $d_i$ & $r_i$ & $p_i$ & $d_i$ & $r_i$\\
\midrule
3 & 2 & 0 & 337 & 21 & 0\\
5 & 4 & 3 & 421 & 420 & 39\\
7 & 3 & 1 & 631 & 45 & 14\\
11 & 10 & 7 & 1321 & 60 & 13\\
13 & 12 & 9 & 1429 & 84 & 27\\
19 & 18 & 17 & 2521 & 1260 & 26\\
29 & 28 & 1 & 5419 & 42 & 36\\
31 & 5 & 0 & 14449 & 84 & 15\\
37 & 36 & 8 & 23311 & 45 & 41\\
41 & 20 & 9 & 29191 & 105 & 9\\
43 & 14 & 6 & 54001 & 180 & 32\\
61 & 60 & 2 & 86171 & 70 & 61\\
71 & 35 & 11 & 92737 & 63 & 12\\
73 & 9 & 2 & 106681 & 105 & 93\\
109 & 36 & 5 & 122921 & 35 & 16\\
113 & 28 & 13 & 152041 & 105 & 18\\
127 & 7 & 3 & 649657 & 63 & 33\\
151 & 15 & 8 & 664441 & 210 & 96\\
181 & 180 & 134 & 870031 & 315 & 243\\
211 & 210 & 144 & 983431 & 315 & 54\\
281 & 70 & 21 & 1711081 & 1260 & 1106\\
331 & 30 & 12 & 1765891 & 630 & 386\\
\bottomrule
\end{tabular}
\caption{The 44 distinct primes and their exponent classes. The two
blocks are consecutive portions of one double cover; they are not
asserted to be separate covers.}\label{tab:cover}
\end{table}

The double-cover condition is a finite statement. For
$t\in\{0,1,\ldots,1259\}$, put
\[
 C(t)=\#\{i:t\equiv r_i\pmod{d_i}\}.
\]
Exact enumeration gives
\begin{center}
\begin{tabular}{rccc}
\toprule
Value of $C(t)$ & 2 & 3 & 4\\
Number of residues & 701 & 518 & 41\\
\bottomrule
\end{tabular}
\end{center}
Thus $C(t)\geq2$ for all 1260 residue classes. Primality of every
$p_i$ can be checked by trial division through $\lfloor\sqrt{p_i}\rfloor$;
the largest such bound is $1328$. All congruences in \eqref{eq:rows}
are checks on explicitly given integers. Finally,
\begin{equation}\label{eq:size}
 R^2=3118371023881<K.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The integer $K$ is positive and ends in 7, hence is odd. The
certificate and \eqref{eq:size} satisfy Lemma~\ref{lem:criterion},
which proves \eqref{eq:omega}. If $a(n)=K$, the least odd semiprime
in \eqref{eq:sequence} would be $2^n+K$, contradicting
\eqref{eq:omega}.
\end{proof}

\section{An arithmetic progression of missing odd gaps}

Let $P=\prod_{i=1}^{44}p_i$. Its exact value is
\begin{equation}
\begin{aligned}
P ={}& 967262201864073966856307198244226989455467416242\cdot 10^{89}\\
&{}+ 452623565369420181810914784986957763325548304688\cdot 10^{41}\\
&{}+ 68176168079098074778620876653567862785135
\end{aligned}
\end{equation}

\begin{corollary}\label{cor:progression}
For every $t\in\N$, the odd positive integer $K+2Pt$ is absent from
A114137. More strongly,
\[
 \Om(2^n+K+2Pt)\geq3\qquad(n,t\in\N).
\]
Consequently, infinitely many odd positive integers are missing.
\end{corollary}

\begin{proof}
Each $p_i$ divides $P$, so replacing $K$ by $K+2Pt$ preserves all
congruences in \eqref{eq:rows}. Also $K+2Pt\geq K>R^2$ and the
replacement is odd. Apply Lemma~\ref{lem:criterion} and the final
argument in the proof of Theorem~\ref{thm:main}. The progression is
strictly increasing, since $P>0$.
\end{proof}

\begin{remark}
The Chinese remainder theorem makes the congruences on $K$ consistent
because their prime moduli are distinct. It yields a unique residue
modulo $P$; adjoining the oddness condition yields a residue modulo
$2P$. This explains both the construction of $K$ and the progression
in Corollary~\ref{cor:progression}. Once Table~\ref{tab:cover} and $K$
are supplied, the proof requires only their finite verification.
\end{remark}

\section{Formal statement and verification}

The formal target is the repository statement
\begin{lstlisting}
theorem conjecture2 :
  answer(False) <->
    forall k : Nat, Odd k -> exists n : Nat, a n = k
\end{lstlisting}
with the repository's definition of $a$, using the infimum of the set
of larger odd semiprimes and natural-number subtraction. The
single-file development \texttt{A114137OddGapConjecture.lean} reproduces
the repository definition of $a$ verbatim at the cited commit and supplies
the certificate, the periodic divisibility argument, a semiprime
obstruction, and the final counterexample. The finite arithmetic is
proved with kernel-checkable proof terms. The development includes
\texttt{\#print axioms} commands for the covering statement, the
semiprime obstruction, and the final theorem. The file was checked with
Lean 4.33.1 and the repository's pinned Mathlib revision
\texttt{0df444a360eaa60ab8c11dca51a86af692955474}. The final theorem
depends only on the standard axioms \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}; it does not depend
on \texttt{sorryAx} or a compiler-trust axiom. The cover is verified
in 42 blocks of 30 residues by ordinary kernel reduction.

The formal proof handles the infimum directly: an equality $a(n)=K>0$
implies that the infimum is positive. For a set of natural numbers,
a positive infimum implies nonemptiness, and the infimum belongs to
the set. This yields a semiprime equal to $2^n+K$, contradicting the
certificate. Thus the proof agrees with the formal definition even
without a separate formal theorem about the existence of large odd
semiprimes.

An independent Python verifier uses only the standard library. It
checks primality, distinctness, the period and residue conditions,
the size bound, and the complete double cover. Its output is a
finite certificate verification; the passage from those checks to
all exponents is the argument in Lemma~\ref{lem:criterion}. The
standalone source and verifier specify the repository commit and
the required Lean and Mathlib versions.

\section*{Related work and availability (December 18, 2026)}
For another construction, see
\href{https://github.com/google-deepmind/formal-conjectures/pull/8071}{S. Burbulla, Formal Conjectures, pull request 8071, November 18, 2026}.
That construction uses a period of $360$ and a 41-digit excluded gap.
The certificate in this manuscript uses a period of $1260$ and 44 distinct
primes. No priority claim is made. This deposit contains the mathematical
manuscript only. The companion code described above is outside the deposit.

\section*{Acknowledgment of AI assistance}

OpenAI Codex assisted in searching for the covering certificate,
deriving and checking the argument, drafting this article, and
developing the Lean formalization and verification scripts. The
certificate and proof are supplied explicitly so that readers can
check the mathematical claims independently.

\end{document}